\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newcommand{\Zp}{\mathbb Z_p}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}

\allowdisplaybreaks[1]
\newcommand{\eps}{\varepsilon}
\newcommand{\RR}{\mathcal{O}}
\title[Cubic descent for translated sums]{Cubic cyclotomic congruences for translated sums of Guo and Schlosser}
\date{December 29, 2026}
\hypersetup{pdftitle={Cubic cyclotomic congruences for translated sums of Guo and Schlosser},pdfauthor={Santiago Pineda Montoya and Vedran Mendusic}}
\begin{document}
\begin{abstract}
We compare a block of a cubic basic hypergeometric sum with a single
summand at a smaller argument. The comparison holds modulo the cube
of the cyclotomic polynomial and is uniform in the block index. Summing
over blocks gives the two truncations in three conjectures of Guo and
Schlosser, with the same multipliers after any translation by a multiple
of the length of a full block. The proof separates the factors that
vanish at a root of unity from the regular factors. Reflection cancels
the second-order variation of the regular factors. Terminating
summations then form a triangular system with invertible diagonal.
We also obtain a pair of limiting functions for the arithmetic sums.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
Guo and Schlosser \cite[Theorems~1.1 and~1.2]{GS} evaluated two
truncations of a basic hypergeometric sum to third order at a root
of unity. Their Conjectures~6.1--6.3 ask for compatible evaluations
when the order runs through successive powers of a fixed base. The
shorter truncation stops at one third of the last index of a full
interval. A comparison at the level of individual blocks gives
both endpoints.

For a positive integer $a$, a nonnegative integer $k$ and an
indeterminate $q$, put
\[
 [a]_q=\frac{1-q^a}{1-q},\qquad
 (x;y)_k=\prod_{t=0}^{k-1}(1-xy^t),\qquad
 (x_1,\ldots,x_j;y)_k=\prod_{v=1}^j(x_v;y)_k.
\]
Fix $\eps\in\{1,-1\}$. Our summands and products are
\[
 A_k(q)=\frac{(q;q^3)_k}{(q^3;q^3)_k},\qquad
 c_k(q)=\eps^k[6k+1]_q A_k(q)^3,
\]
\[
 K_M=\frac{M-1}{3},\quad
 R_M(q)=\frac{(\eps q^3;q^3)_{K_M}}{(\eps q^2;q^3)_{K_M}},\quad
 L_M(q)=q^{-2K_M}[M]_q R_M(q).
\]
Here $M\ge1$ and $M\equiv1\bmod3$, so $L_1=R_1=1$. An integer $H>1$ is admissible if
\[
 H\equiv1\pmod3\quad(\eps=1),\qquad
 H\equiv1\pmod6\quad(\eps=-1).
\]
For the $H$th cyclotomic polynomial $\Phi_H(q)$ we work in
$\RR_H=\mathbb Q[q]_{(\Phi_H)}$. A congruence with a product of
cyclotomic powers as modulus means the corresponding congruence in
each such local ring, after cancellation.

\subsection{Main results}
The first result compares a translated block with its term at the next
level. Its proof is in Section~\ref{blocksec}.
\begin{introtheorem}[One block]\label{block}
For every admissible $H$ and integer $\ell\ge0$ we have
\begin{align}
 \sum_{i=0}^{K_H}c_{\ell H+i}(q)
 &\equiv L_H(q)c_\ell(q^H)\pmod{\Phi_H(q)^3},\label{blockeq}\\
 c_{\ell H+i}(q)&\equiv0\pmod{\Phi_H(q)^3}
 \qquad (K_H<i<H).\label{zeroeq}
\end{align}
\end{introtheorem}

For an admissible $n$, integers $m,r\ge0$ and $d\in\{1,3\}$ define
\[
 S^{(d)}_{r,m}(q)=\sum_{k=mn^r}^{mn^r+(n^r-1)/d}c_k(q),\qquad
 S^{(d)}_{0,m}(q)=c_m(q).
\]
The dependence on $n$ and $\eps$ is suppressed. Set
\[
 \mathcal M_r(q)=
 \begin{cases}
 \displaystyle\prod_{a=1}^r\Phi_{n^a}(q)^3,&\eps=1,\\[2pt]
 \displaystyle[n^r]_q\prod_{a=1}^r\Phi_{n^a}(q)^2,&\eps=-1.
 \end{cases}
\]
For composite bases the second modulus can have additional irreducible
factors. We account for them in Section~\ref{descsec}.
\begin{introtheorem}[Translated intervals]\label{tower}
Let $n$ be admissible, $r\ge1$, $m\ge0$ and $d\in\{1,3\}$ be integers.
Then
\begin{equation}\label{tower-eq}
 S^{(d)}_{r,m}(q)\equiv
 q^{-2K_n}[n]_q\,\frac{R_{n^r}(q)}{R_{n^{r-1}}(q^n)}
 S^{(d)}_{r-1,m}(q^n)\pmod{\mathcal M_r(q)} .
\end{equation}
\end{introtheorem}

For a prime $p\equiv1\bmod3$ let $\Gamma_p$ denote Morita's
$p$-adic gamma function, specified in Section~\ref{arithsec}.
Write $(x)_k=\prod_{i=0}^{k-1}(x+i)$ and put
\[
 f(k)=\eps^k(6k+1)\frac{(1/3)_k^3}{(k!)^3},\qquad
 T^{(d)}_{r,m}=\sum_{k=mp^r}^{mp^r+(p^r-1)/d} f(k),\qquad
 \lambda_\eps=\begin{cases}p\Gamma_p(2/3)^3,&\eps=1,\\p,&\eps=-1.\end{cases}
\]
The specialization requires control of denominators even for
translations with $m\ge p$. We give the details in
Section~\ref{arithsec}.
\begin{introcorollary}[Arithmetic descent]\label{arith}
For every prime $p\equiv1\bmod3$, every $m\ge0$, $r\ge1$, both signs
and $d\in\{1,3\}$,
\[
 T^{(d)}_{r,m}\equiv \lambda_\eps T^{(d)}_{r-1,m}\pmod{p^{3r}},
 \qquad T^{(d)}_{r,m}\in p^r\Zp .
\]
\end{introcorollary}

\subsection{Relation with earlier results}
At $m=0$ Theorem~\ref{tower} gives Conjectures~6.2 and~6.3 of
\cite{GS}, in that order for the negative and positive signs. With
$m=0$ and $\eps=1$, Corollary~\ref{arith} gives Conjecture~6.1.
The alternating arithmetic result at $m=0$ is due to Guo and Zudilin
\cite[Theorem~3.5, (3.22)]{GZ}. Their basic hypergeometric series has
base $q^2$ and an additional factor
$q^k(-q^3;q^6)_k/(-q^5;q^6)_k$. See also Wang and Yue \cite{WY}
for a generalization in this line of work. Guo and Wang \cite{GW}
give refinements at the first prime level. The use of a reciprocal
pair of parameters follows creative microscoping \cite{GZ,Micro}.
Our additional step is to recover the individual translated blocks
from terminating sums. The unshifted alternating arithmetic congruence
and both unshifted first-level evaluations are earlier results.
For the translated alternating arithmetic sum with $d=3$,
our earlier \cite[Theorem~29.1]{Periods} gives an even stronger
bound. Indeed, taking $a=1/3$, $h=1$ and $b=r$ there gives the
multiplier $p$ and the exponent
$3r+3v_p((1/3)_m/m!)+v_p(2m+1/3)$, where $v_p(p)=1$.
Here the comparison is made before specialization, in the
cyclotomic local rings, for both signs and both endpoints.

\section{Proof strategy and dependencies}
The terminating identity provides one linear equation at each index
$j$. At order $H$ its first $j+1$ blocks acquire different multipliers.
Reflection makes the regular part of the deformation disappear from
the sums to cubic precision. The comparison then reduces to a triangular
system. Multiplicativity of the closed product is used both in this
system and at the descent step.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 every node/.style={font=\small,align=center},
 p/.style={draw,rounded corners=2pt,inner sep=4pt,text width=3.95cm,minimum height=1.05cm},
 m/.style={p,thick,fill=black!6}]
\node[p] (s) at (-4.95,0) {Finite summation\\Lemma~\ref{finite}};
\node[p] (f) at (0,0) {Reflection and tails\\Lemma~\ref{reflect}};
\node[p] (r) at (4.95,0) {Product comparison\\Lemma~\ref{prod}};
\node[p] (t) at (-4.95,-1.8) {Termination\\\eqref{terminates}};
\node[p] (v) at (0,-1.8) {Regular factors\\Lemma~\ref{deform}};
\node[m] (a) at (0,-3.6) {Theorem~\ref{block}\\one block};
\node[m] (b) at (0,-5.4) {Theorem~\ref{tower}\\translated intervals};
\node[p] (d) at (-4.95,-5.4) {Denominators\\Lemma~\ref{denom}};
\node[p] (g) at (4.95,-5.4) {Gamma quotient\\Lemma~\ref{gamma}};
\node[m] (c) at (0,-7.2) {Corollary~\ref{arith}\\arithmetic descent};
\node[p] (l) at (0,-9) {Limiting functions\\Proposition~\ref{limits}};
\draw[->] (s)--(t);
\draw[->] (f)--(v);
\draw[->] (v)--(a);
\draw[->] (t)|-(a);
\draw[->] (r)|-(a);
\draw[->] (r.south east) -- (7.35,-1) -- (7.35,-4.5) -- (2.75,-4.5) --(b.north east);
\draw[->] (a)--(b);
\draw[->] (b)--(c);
\draw[->] (d)|-(c);
\draw[->] (g)|-(c);
\draw[->] (c)--(l);
\end{tikzpicture}

\small Arrows lead from inputs to conclusions. Shaded boxes are the main
results. Lemma~\ref{reflect} is used again for proper divisors in
Theorem~\ref{tower}. The finite identity of \cite[\S\S2--3]{GS}
and the gamma identities are proved below.
\end{center}

\section{A terminating summation}\label{finite-sec}
We include a polynomial proof of the finite very-well-poised
\({}_6\phi_5\) summation used in \cite[(2.5) and \S3]{GS}. It permits
specialization at either sign without a convergence assumption on an
infinite series.

\begin{lemma}\label{finite}
For indeterminates $a,b,c,y$ and $j\ge0$,
\begin{equation}
 \sum_{k=0}^j\frac{1-ay^{2k}}{1-a}
 \frac{(a,b,c,y^{-j};y)_k}{(y,ay/b,ay/c,ay^{j+1};y)_k}
 \left(\frac{ay^{j+1}}{bc}\right)^k
 =\frac{(ay,ay/(bc);y)_j}{(ay/b,ay/c;y)_j}.\label{finite-eq}
\end{equation}
\end{lemma}
\begin{proof}
Use induction starting with $j=0$. Set $z=1/c$ and multiply both
sides by $(ayz;y)_j$. The $k$th term is polynomial in $z$ of degree
at most $j$, since $z^k(c;y)_k=\prod_{0\le i<k}(z-y^i)$ and the other
uncancelled factor involving $z$ is $(ay^{k+1}z;y)_{j-k}$. The right
side has the same degree bound.

For $z=y^u$, $0\le u<j$, the series stops at $k=u$.
Interchange the two numerator parameters $y^{-j}$ and $y^{-u}$,
along with their associated denominators. Induction applies with
length $u$. To see why the products agree, before clearing
denominators the right side becomes
\[
 \frac{(ay;y)_j(ay;y)_u}{(ay;y)_{j+u}}\,
 \frac{(ay/b;y)_{j+u}}{(ay/b;y)_j(ay/b;y)_u},
\]
which is symmetric in $j,u$.
At $z=1/(ay^j)$ the cleared terms with $k<j$ vanish. The remaining
one equals
\[
 \frac{1-ay^{2j}}{1-a}
 \frac{(a,b,ay^j,y^{-j};y)_j}{(y,ay/b,ay^{j+1};y)_j}
 (y/b)^j
 =\frac{(ay;y)_j}{(ay/b;y)_j}(y^{1-j}/b;y)_j .
\]
Indeed the ratio $(ay^j;y)_j/(ay^{j+1};y)_j$ cancels the first
numerator up to $1-ay^j$, and
$(y^{-j};y)_j/(y;y)_j=(-1)^jy^{-j(j+1)/2}$.
Reversing $(b;y)_j$ gives the last factor on the right. This is
the cleared right side at the extra point. The $j+1$ points are
distinct over $\mathbb Q(a,b,y)$, proving the identity.
\end{proof}

For an indeterminate $x$ deform two of the three ratios by setting
\[
 c_k(x;v)=\eps^k[6k+1]_x A_k(x)
 \frac{(vx,x/v;x^3)_k}{(vx^3,x^3/v;x^3)_k}.
\]
Here $c_k(x;1)=c_k(x)$. For $D=3j+1$ use
$y=x^3$, $a=x$, $b=x^{1+D}$, $c=\eps x^2$ in
Lemma~\ref{finite}. Then $y^{-j}=x^{1-D}$,
$ay/c=c$, and $ay^{j+1}/(bc)=\eps$. We obtain
\begin{equation}\label{terminates}
 \sum_{k=0}^j c_k(x;x^D)=
 \frac{(x^4,\eps x^{1-D};x^3)_j}
 {(x^{3-D},\eps x^2;x^3)_j}
 =\eps^j L_D(x).
\end{equation}
For the second equality, the negative exponents in the ratio are
$-3t$ and $-3t+2$ for $1\le t\le j$. Each pair contributes
$\eps x^{-2}(1-\eps x^{3t})/(1-x^{3t-2})$. The uncancelled ratio
$(x^4;x^3)_j/(x;x^3)_j$ is $[D]_x$. The sign $\eps^j$ is essential
when $D$ is even.

\section{Local calculations at a root of unity}
Let $H$ be admissible, $\zeta$ a primitive $H$th root of unity,
$K=K_H$ and $Q=q^H$. In $\RR_H$, $Q-1$ generates the same ideal as
$\Phi_H(q)$ since the zeros of $q^H-1$ are simple. Thus vanishing
at $\zeta$ to a given order tests divisibility by the corresponding
power of $\Phi_H$.

\begin{lemma}[Reflection and vanishing]\label{reflect}
Let $s>1$ be admissible, or let $s\equiv5\bmod6$ and $\eps=-1$.
Let $\xi$ have order $s$. Choose $u\in\{1,2\}$ with
$us\equiv1\bmod3$, and set $J=(us-1)/3$.
For integers $b\ge0$ we have
\begin{align}
 c_{bs+i}(\xi)&=\eps^b\left(\prod_{v=0}^{b-1}
 \frac{3v+u}{3v+3}\right)^3c_i(\xi) &&(0\le i\le J),\label{factor}\\
 c_{bs+i}(q)&\equiv0\pmod{\Phi_s(q)^3} &&(J<i<s),\label{tail}\\
 c_{J-i}(\xi)&=-c_i(\xi) &&(0\le i\le J).\label{reflect-eq}
\end{align}
\end{lemma}
\begin{proof}
An exponent divisible by $s$ will be called aligned. Within a block
of $s$ factors of $A_k$, alignment occurs at offsets $J$ in the
numerator and $s-1$ in the denominator, with offsets starting at zero.
Each complete block contributes
$(1-q^{(3v+u)s})/(1-q^{(3v+3)s})$, whose value after cancellation
is $(3v+u)/(3v+3)$. The nonzero residues in both products form
permutations, so their regular factors cancel at $\xi$. For
$i\le J$ the remaining partial product gives $A_i(\xi)$. Also
$\eps^s=\eps$ and $[6(bs+i)+1]_\xi=[6i+1]_\xi$. This proves
\eqref{factor}. For $J<i<s$ there is one extra aligned numerator
in $A_{bs+i}$, proving \eqref{tail} after cubing.

For $0\le t<J$ write $a_t=\xi^{3t+1}$ and $b_t=\xi^{3t+3}$.
The equalities $a_{J-1-t}=b_t^{-1}$ and $b_{J-1-t}=a_t^{-1}$
give
\[
 A_J(\xi)=(-1)^J\xi^{-3J(J+1)/2},\qquad
 A_{J-i}(\xi)=A_J(\xi)\xi^{2i}A_i(\xi).
\]
For the latter equality, the final $i$ factors in $A_J$ have
product $\xi^{-2i}/A_i(\xi)$. Since
$9J(J+1)/2=(us-1)(us+2)/2$, we have
$\eps^J A_J(\xi)^3=\xi$. In detail, for odd $s$ the exponent
$9J(J+1)/2$ is $-1$ modulo $s$ and either $\eps=-1$ or $J$ is
even. For even $s$ one has $u=1$, $\eps=1$, $J$ odd, and the
exponent is $s/2-1$ modulo $s$. Here $\xi^{s/2}=-1$ cancels the
sign. Finally $[6(J-i)+1]_\xi=-\xi^{-(6i+1)}[6i+1]_\xi$ gives
\eqref{reflect-eq}, including a possible zero central term.
\end{proof}

The next comparison needs two orders of vanishing. The factor
$[H]_q$ later provides a third order.
\begin{lemma}\label{prod}
If $D=3j+1$, $j\ge0$, the factors $R_{HD}(q),R_H(q),R_D(Q)$
are units of $\RR_H$ and
\begin{align}
 R_{HD}(q)&\equiv R_H(q)R_D(Q)\pmod{\Phi_H(q)^2},\label{Rmult}\\
 L_{HD}(q)&\equiv L_H(q)L_D(Q)\pmod{\Phi_H(q)^3}.\label{Lmult}
\end{align}
\end{lemma}
\begin{proof}
We have $K_{HD}=K+jH$. The first $K$ ratios give $R_H$, a unit
because the exponents lie between $1$ and $H-1$ and in the alternating
case $H$ is odd. Split the remaining $jH$ ratios into $j$ blocks.
In block $b$, $0\le b<j$, the numerator exponents are
\[
 (3b+1)H+2,\ (3b+1)H+5,\ldots,(3b+4)H-1 .
\]
The denominator exponents are one less. The two aligned exponents
are $(3b+3)H$ above and $(3b+2)H$ below. All their ratios together
give $R_D(Q)$, a unit since each tends to $(3b+3)/(3b+2)$ for the
positive sign and to $1$ otherwise.

For each residue $s\ne0$ modulo $H$ let $u_s,w_s$ be the unique
numerator and denominator exponents in that class. The regular
product has value one at $\zeta$. Reflection $a\mapsto (6b+5)H-a$
interchanges the two lists, giving $u_s-w_s=u_{-s}-w_{-s}$.
The sum of the differences over nonzero residues vanishes, since
the total difference and the aligned difference are both $H$.
With $g(x)=x/(1-x)$, the logarithmic derivative with respect to
$q\,d/dq$ of the regular product at $\zeta$ is
\[
 -\sum_{s\ne0}(u_s-w_s)g(\eps\zeta^s)
 =-\tfrac12\sum_{s\ne0}(u_s-w_s)
   \bigl(g(\eps\zeta^s)+g(\eps\zeta^{-s})\bigr)=0.
\]
Here $g(x)+g(x^{-1})=-1$, also for the self-paired residue when
$H$ is even. This proves \eqref{Rmult}. Now $[HD]_q=[H]_q[D]_Q$,
$K_{HD}=K+HK_D$ and $[H]_q$ has a simple zero at $\zeta$.
These facts give \eqref{Lmult}.
\end{proof}

\section{Recovering individual blocks}\label{blocksec}
For each $\ell\ge0$ put $C_\ell=\sum_{i=0}^K c_{\ell H+i}(q)$.
At stage $j$ use $D=3j+1$. For $0\le\ell\le j$ define
\[
 V_{\ell j}(Q)=\prod_{v=0}^{\ell-1}
 \frac{(1-Q^{3v+1+D})(1-Q^{3v+1-D})}{(1-Q^{3v+1})^2}
 \frac{(1-Q^{3v+3})^2}{(1-Q^{3v+3+D})(1-Q^{3v+3-D})}.
\]
All exponents are nonzero, since $3v+1<D$ and $3v+3<D$.
Each $1-Q^t$ has simple vanishing at $Q=1$, with leading
coefficient $-t$. Hence $V_{\ell j}$ is a unit in $\RR_H$, even
when $\ell=j$. Direct substitution gives
\begin{equation}\label{small}
 V_{\ell j}(Q)c_\ell(Q)=c_\ell(Q;Q^D).
\end{equation}

\begin{lemma}\label{deform}
For $0\le\ell\le j$ we have
\[
 \sum_{i=0}^{K}c_{\ell H+i}(q;Q^D)
 \equiv V_{\ell j}(Q) C_\ell\pmod{\Phi_H(q)^3}.
\]
For $\ell<j$, every deformed term with $K<i<H$ vanishes
modulo the same power.
\end{lemma}
\begin{proof}
Keep the weight $\eps^k[6k+1]_q$ outside the calculation, so its
possible zero introduces no division. For $k=\ell H+i$, $i\le K$,
divide the two deformed Pochhammer ratios by their undeformed
counterparts. Their aligned factors give precisely $V_{\ell j}(Q)$.
For a remaining factor use the identity
\[
 \frac{(1-xQ^D)(1-xQ^{-D})}{(1-x)^2}=1-\eta h(x),
 \quad h(x)=\frac{x}{(1-x)^2},\quad
 \eta=Q^D+Q^{-D}-2=\frac{(Q^D-1)^2}{Q^D}.
\]
As $\eta\in(\Phi_H^2)$, it suffices to determine its coefficient
modulo $\Phi_H$. The reciprocal of a denominator factor contributes
$+\eta h(x)$ to this precision. Entire regular blocks cancel in this
coefficient by permutation. Thus the remaining product is
$1-\eta F_i$ modulo $\Phi_H^3$, with $F_i$ represented at $\zeta$ by
\[
 F_i=\sum_{t=0}^{i-1}\bigl(h(\zeta^{3t+1})-h(\zeta^{3t+3})\bigr).
\]
This use of a residue class is independent of its lift, as changing a
lift adds a multiple of $\Phi_H^3$ to the product.
The summands reverse sign under $t\mapsto K-1-t$ because
$h(x)=h(x^{-1})$. Consequently $F_K=0$ and $F_{K-i}=F_i$.
Equations \eqref{factor} and \eqref{reflect-eq} for $s=H$ now yield
\[
 \sum_{i=0}^K c_{\ell H+i}(\zeta) F_i=0,
\]
by pairing $i$ with $K-i$. This removes the entire term in $\eta$.
For $\ell<j$ and $K<i<H$ each numerator has $\ell+1$ aligned
factors against $\ell$ below. Deformation shifts the aligned exponents
by $0$ or $\pm HD$ and none of the resulting exponents is zero
because $3\ell+1<D$ and $3\ell<D$. All regular factors remain
units, proving the tail assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{block}]
Apply \eqref{terminates} at $x=q$ with parameter $HD$ and upper limit
$K+jH$. By Lemma~\ref{deform},
\[
 \sum_{\ell=0}^j V_{\ell j}(Q)C_\ell
 \equiv\eps^{K+jH}L_{HD}(q)\pmod{\Phi_H(q)^3}.
\]
The sign is $\eps^j$, since the alternating case has even $K$ and
odd $H$. By \eqref{Lmult}, \eqref{terminates} at $x=Q$ and
\eqref{small}, we obtain
\[
 \sum_{\ell=0}^j V_{\ell j}(Q)
 \bigl(C_\ell-L_H(q)c_\ell(Q)\bigr)\equiv0\pmod{\Phi_H(q)^3}.
\]
At $j=0$ the coefficient is one. Once the differences for $\ell<j$
vanish, division by the unit $V_{jj}$ proves \eqref{blockeq} for
$\ell=j$. Equation \eqref{zeroeq} is \eqref{tail}. This completes
Theorem~\ref{block}.
\end{proof}

\section{Descent along a tower}\label{descsec}
\begin{proof}[Proof of Theorem~\ref{tower}]
Fix $1\le a\le r$ and put $H=n^a$, $h=H/n$, $N=n^{r-a}$ and
$Q=q^H$. The endpoints of the translated interval are
\[
 HmN,\qquad H\bigl(mN+(N-1)/d\bigr)+(H-1)/d.
\]
Theorem~\ref{block} therefore gives
\begin{equation}\label{higher}
 S^{(d)}_{r,m}(q)\equiv L_H(q) S^{(d)}_{r-a,m}(Q)
 \pmod{\Phi_H(q)^3}
\end{equation}
for either endpoint. For $h>1$, $q\mapsto q^n$ sends a primitive
$H$th root to a primitive $h$th root with nonzero derivative. Thus
the same comparison one level lower gives
\[
 S^{(d)}_{r-1,m}(q^n)\equiv L_h(q^n) S^{(d)}_{r-a,m}(Q)
 \pmod{\Phi_H(q)^3}.
\]
For $h=1$ this is an equality. The sums at $Q=1$ are regular because
each ratio $(1-Q^{3i+1})/(1-Q^{3i+3})$ is regular there.

Let $B$ be the multiplier in \eqref{tower-eq}. Both quotients
\[
 \frac{R_{HN}(q)}{R_H(q)R_N(Q)},\qquad
 \frac{R_{hN}(q^n)}{R_h(q^n)R_N(Q)}
\]
are units congruent to $1$ modulo $\Phi_H^2$ by Lemma~\ref{prod}
(the second equals $1$ for $h=1$). In particular $B$ is regular.
Since $[n]_q[h]_{q^n}=[H]_q$ and $K_n+nK_h=K_H$, the ratio
$B L_h(q^n)/L_H(q)$ is the first quotient divided by the second.
Hence $B L_h(q^n)-L_H(q)$ is a multiple of $\Phi_H^3$, which proves
the required comparison at order $H$.

For $\eps=-1$ take any divisor $s>1$ of $n^r$. It is odd and
coprime to $3$. At a primitive $s$th root, every full $s$-block and
every block ending at offset $J$ of Lemma~\ref{reflect} sums to zero
by \eqref{factor}--\eqref{reflect-eq}. The translated interval starts
at offset zero. Its endpoint has offset $s-1$ when $d=1$, and $J$
when $d=3$ because $3J\equiv-1\bmod s$. Thus $[n^r]_q$ divides the
upper sum. The same reasoning gives the factor $[n^{r-1}]_{q^n}$
for the lower sum, with the trivial factor $1$ when $r=1$.
More precisely, if $q^n=1$ at this root, the lower sum is regular
and $[n]_q=0$. Otherwise apply the block argument at the order of
$q^n$. All factors $1+q^t$ in the product ratio are units at odd
orders. Together with $[n]_q[n^{r-1}]_{q^n}=[n^r]_q$ this gives
the additional simple factors. Taking the maximum multiplicity at
each irreducible factor yields $\mathcal M_r$ and proves
Theorem~\ref{tower}.
\end{proof}

\section{Arithmetic specialization}\label{arithsec}
Take $n=p$ prime with $p\equiv1\bmod3$. Both moduli then equal
$\prod_{a=1}^r\Phi_{p^a}(q)^3$. Evaluating them at $1$ gives $p^{3r}$.
For this evaluation to give a congruence we must also examine the
reduced denominators.

\begin{lemma}\label{denom}
With $n=p$ every term on either side of \eqref{tower-eq}, including
the multiplier, can be written over an integral polynomial whose
value at $1$ is prime to $p$.
\end{lemma}
\begin{proof}
All denominator factors before cancellation are, up to sign, powers
of $q$ or products of monic cyclotomic polynomials. For $t>1$ the
value $\Phi_t(1)$ equals $\ell$ when $t$ is a power of a prime
$\ell$, and $1$ otherwise. Indeed $\prod_{t\mid b,\,t>1}\Phi_t(1)=b$
by the factorization of $[b]_q$, giving the formula by induction.
We must exclude $\Phi_1$ and $\Phi_{p^a}$ for \emph{all} $a\ge1$.

The counts of factors $1-q^e$ cancel at $1$ in every $A_k$ and in
each positive-sign $R$ ratio. The negative-sign $R$ factors equal
$2$ there. At order $s=p^a$ the numerator of $A_k$ aligns at offset
$(s-1)/3$ and the denominator at $s-1$. Hence the latter never
has more aligned factors, irrespective of $k$. For $R_{p^r}$ with
$\eps=1$ and $a\le r$ one has
\[
 K_{p^r}=sK_{p^{r-a}}+(s-1)/3.
\]
The aligned offsets for the numerator and denominator are $s-1$ and
$2(s-1)/3$, respectively. The last partial block ends before both.
Thus numerator and denominator counts agree, and for $a>r$ no
factor aligns. For $\eps=-1$ the factors are all units at odd
orders. In every lower expression with argument $q^p$ the order
drops to $p^{a-1}$, including order one at $a=1$, and the substitution
has nonzero derivative. This proves the lemma.
\end{proof}

By Lemma~\ref{denom} we may clear the denominators in
\eqref{tower-eq} using an integral common denominator with unit value
at $1$. The modulus is monic, so divisibility of the resulting
numerator over $\mathbb Q[q]$ implies divisibility over $\mathbb Z[q]$
by polynomial division. At $q=1$ each $A_k$ tends to $(1/3)_k/k!$.
The multiplier is $p$ for $\eps=-1$. For $\eps=1$ it is $pU_r$,
where
\[
 U_r=\frac{(1)_{K_{p^r}}/(2/3)_{K_{p^r}}}
 {(1)_{K_{p^{r-1}}}/(2/3)_{K_{p^{r-1}}}} .
\]

\begin{lemma}\label{gamma}
For $r\ge1$, the number $U_r$ is a $p$-adic unit and satisfies
\[
 U_r\equiv\Gamma_p(2/3)^3\pmod{p^{2r}}.
\]
\end{lemma}
\begin{proof}
Morita's function \cite{Morita} is the continuous extension of
$\Gamma_p(t)=(-1)^t\prod_{1\le i<t,\ p\nmid i}i$ at positive
integers. To see continuity on the dense set of such integers, note
that the units in any interval of $p^a$ consecutive integers have
product $-1$ modulo $p^a$, for $a\ge1$. Pair inverses, using that
only $1,-1$ are self-inverse since $p$ is odd. The sign from
$(-1)^{p^a}$ cancels this product. Hence the function preserves
congruences modulo $p^a$ and extends uniquely to $\Zp$ with unit values.

Write $g(x)=-x$ for $x\in\Zp^\times$ and $g(x)=-1$ for $x\in p\Zp$.
The recursion $\Gamma_p(x+1)=g(x)\Gamma_p(x)$ holds by continuity.
Consequently $P(x)=\Gamma_p(x)\Gamma_p(1-x)$ has
$P(x+1)/P(x)=g(x)/g(-x)$, equal to $-1$ on units and $1$ otherwise.
As $\Gamma_p(1)=-1$ and $\Gamma_p(0)=1$, this proves by induction
and continuity
\[
 P(x)=(-1)^{\langle x\rangle},\qquad
 \langle x\rangle\in\{1,\ldots,p\},\quad\langle x\rangle\equiv x\bmod p.
\]

Put $K=K_{p^r}$, $k=K_{p^{r-1}}$, $h=p^r/3$. The multiples of $p$
among the factors of $(1)_K$ are $p(1+j)$ and those in $(2/3)_K$
are $p(2/3+j)$, both for $0\le j<k$. Indeed $K=pk+(p-1)/3$,
and the denominator offset is $2(p-1)/3$. Removing these factors
cancels the lower quotient. Iterating the recursion gives
\[
 U_r=\frac{\Gamma_p(2/3+h)\Gamma_p(2/3)}
 {\Gamma_p(1)\Gamma_p(1/3+h)}
 =\Gamma_p(2/3+h)\Gamma_p(2/3-h)\Gamma_p(2/3).
\]
Here $\langle1/3+h\rangle=(2p+1)/3$ is odd. For $x\in\Zp$ and
$u\in p^r\Zp$ we have
\[
 \Gamma_p(x+u)\Gamma_p(x-u)/\Gamma_p(x)^2\equiv1\bmod p^{2r}.
\]
Indeed for positive integers $x>u$ with $p^r\mid u$ the ratio is
\[
 \prod_{\substack{x\le i<x+u\\ p\nmid i}}\frac{i}{i-u}
 \equiv 1+u\sum_{\substack{x\le i<x+u\\p\nmid i}}i^{-1}
 \equiv1\pmod{p^{2r}}.
\]
The reciprocal sum vanishes modulo $p^r$ in each consecutive block
of $p^r$ terms by pairing opposite residues. These integer pairs
are dense in the specified domain, since $x$ may be increased by any
sufficiently large multiple of the approximating modulus. Taking
$x=2/3$ and $u=h$ proves the claim.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{arith}]
The specialization and Lemma~\ref{gamma} show that at each step
the previous sum is multiplied by $p$ times a unit, up to an error
in $p^{3r}\Zp$. The initial value $f(m)$ is integral by
Lemma~\ref{denom}. Induction gives $T^{(d)}_{r,m}\in p^r\Zp$.
In the positive case replacing $U_r$ by $\Gamma_p(2/3)^3$ changes
the right side by an element of $p^{1+2r+r-1}\Zp$. This proves
Corollary~\ref{arith}.
\end{proof}

\section{Limits, examples and scope}
For fixed $p$ and $\eps$ define $(Dg)(m)=\sum_{i=0}^{p-1}g(pm+i)$
on functions of nonnegative integers. Both cutoffs have uniform
limits after normalization.

\begin{proposition}\label{limits}
Under the assumptions of Corollary~\ref{arith} there are functions
$F_1,F_3:\mathbb Z_{\ge0}\to\Zp$ such that for $d=1,3$ and $r\ge0$,
\[
 F_d(m)-\lambda_\eps^{-r}T^{(d)}_{r,m}\in p^{2r+2}\Zp
 \qquad(m\ge0).
\]
Writing $k_0=(p-1)/3$, we have
\[
 DF_1=\lambda_\eps F_1,\qquad
 \lambda_\eps F_3(m)=\sum_{i=0}^{k_0-1}F_1(pm+i)+F_3(pm+k_0).
\]
\end{proposition}
\begin{proof}
The difference of consecutive normalized terms at levels $r+1,r$
has valuation at least $3(r+1)-(r+1)=2r+2$, uniformly in $m$.
Completeness and the ultrametric inequality give the limits and
the stated bound. The full interval at level $r+1$ partitions into
$p$ full intervals at level $r$ with shifts $pm+i$.
The short interval partitions into $k_0$ full intervals and one
short interval, since $(p^{r+1}-1)/3=k_0p^r+(p^r-1)/3$.
Divide these partitions by $\lambda_\eps^r$ and pass to the limit.
\end{proof}

\subsection{The cubic exponent and a translated example}
The power in Theorem~\ref{block} cannot be raised uniformly. For
$\eps=1$, $H=4$, $\ell=0$, the difference in \eqref{blockeq} is
\[
 1+\frac{[7]_q}{[3]_q^3}
 -\frac{(1+q^2)[3]_q}{q^2}
 =-\frac{(1+q)^4(q^2+1)^3}{q^2[3]_q^3}.
\]
Multiplication by $q^2[3]_q^3$ verifies the factorization.
Neither $1+q$ nor $[3]_q$ vanishes at $q=\sqrt{-1}$.

At $p=7$, $m=2$, $r=1$ one has $f(2)=104/729\equiv146\bmod343$.
Since $2/3\equiv17\bmod49$,
$\Gamma_7(2/3)\equiv-\prod_{1\le i<17,\,7\nmid i}i\equiv47\bmod49$.
Thus both truncations, beginning at $14$ and ending at $16$ or $20$,
give
\[
 T^{(d)}_{1,2}\equiv
 \begin{cases}
 7\cdot41\cdot146\equiv56\bmod343,&\eps=1,\\
 7\cdot146\equiv336\bmod343,&\eps=-1.
 \end{cases}
\]
The shifts are multiples of the full length. Primes $p\equiv2\bmod3$
have a different aligned numerator offset.

\section{Code and reproducibility}
The companion files are archived at Zenodo, \href{https://doi.org/10.5281/zenodo.25765547}{doi:10.5281/zenodo.25765547}, directory \texttt{N9/}.

Run \texttt{python3 check.py} for finite tests by rational summation
and truncated power series over finite fields. The proofs are independent
of these tests.

\section*{Provenance statement}
OpenAI's ChatGPT and Codex assisted with derivations, literature searches, writing and checks. The text mixes human-written and AI-generated material. The authors report partial human understanding; independent human verification of the complete argument remains pending.

\end{document}